\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1in,vmargin=0.875in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Synchronization with a commutative binary operation and a single transposition},pdfauthor={Pakin Methawisal},pdfsubject={Synchronization of deterministic bottom-up tree automata}}
\setlist[enumerate]{itemsep=3pt,topsep=5pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\height}{\operatorname{ht}}
\newcommand{\lf}{\operatorname{lf}}
\newcommand{\none}{\mathsf{none}}
\newcommand{\carry}{\mathsf{carry}}
\newcommand{\idle}{\mathsf{idle}}
\newcommand{\Sq}{\operatorname{Sq}}
\newcommand{\D}{\mathsf D}
\newcommand{\Lc}{\mathsf L}
\newcommand{\Rc}{\mathsf R}

\title{Synchronization with a commutative binary operation\\and a single transposition}
\ifdefined\JournalEmail
\author{Pakin Methawisal\\[3pt]
\small Mahidol University International College, Mahidol University\\
\small 999 Phutthamonthon 4 Rd., Salaya, Phutthamonthon, Nakhon Pathom 73170, Thailand\\
\small Corresponding author\quad\href{mailto:\JournalEmail}{\texttt{\JournalEmail}}}
\date{}
\else
\author{Pakin Methawisal\\[3pt]
\small Mahidol University International College, Mahidol University}
\date{28 December 2026}
\fi
\begin{document}
\maketitle
\begin{abstract}
We study the smallest trees that force a fixed root state in a deterministic bottom-up tree automaton when every leaf independently ranges over the whole state set. We construct a family with one total commutative binary operation, one unary permutation that swaps just two states, and no constants. For $n\ge3$ the automaton has $18n+8$ states. With $L=n(2^n-1)$, the minimum height of a synchronizing context is $4L+6$ and its minimum number of leaves is $2^{2L+6}$. One context attains both minima. Padding preserves both costs, giving exponential height and doubly exponential leaf count at every state count from $62$ onward. The construction encodes a binary counter in sets of possible states. Separate scores for three parts of each set give lower bounds for arbitrary context shapes. The same encoding proves that deciding synchronization from explicit tables is EXPTIME-complete under the stated operation restrictions, even when two binary gates suffice to reset a shared input.
\par\smallskip\noindent\textbf{Keywords}\quad Tree automata, synchronization, term height, leaf complexity, commutative operations, EXPTIME-completeness.
\end{abstract}

\section{Introduction}
How many independent inputs does it take to erase all information about their values? In a tree automaton a long unary chain can make a synchronizing context very tall while using few inputs. We ask how large the minimum height and the minimum number of leaves can be simultaneously when the binary operation is commutative and the only unary operation swaps two states.

Bla\v{z}ej, Janou\v{s}ek and Plach\'y~\cite[Section~5.1, Theorem~15]{BJP} use a binary counter to obtain exponential height with a linearly growing alphabet. Their proof bounds the depth of \emph{every} variable from below. Since their construction uses binary symbols, a depth bound $D$ of this kind already forces at least $2^D$ leaves. They also discuss a symmetric construction forcing matching subtrees~\cite[pp.~237--238]{BJP}.

Herrmann and M\"orbitz~\cite[Lemma~13, Remark~14 and Theorem~17]{HM} work with a fixed alphabet of one unary and one binary symbol, with no constants. For $N\ge5$ their Theorem~17 gives reset threshold $g(N)+1$, where $g(N)$ is the maximum order of a permutation on $N$ points. Their mechanism separates height from leaf count particularly clearly. In the notation of~\cite[Section~4]{HM}, put $m=\operatorname{lcm}(\ell_1,\ldots,\ell_k)$. Their binary gate sends the full Cartesian square to $A_0$, their unary permutation sends $A_0$ to $F$ in $m-1$ steps, and the binary gate sends $F\times F$ to a singleton. The following term therefore synchronizes with four leaves.
\[
 f\bigl(w^{m-1}(f(x_1,x_2)),\,w^{m-1}(f(x_3,x_4))\bigr).
\]
Here $w$ has order $m$, which is unbounded in their family, and $f$ depends on input order. For instance, take a point other than the last in a block of length at least two and any point in another block. Reversing the inputs changes which block supplies the output.

Section~6 of~\cite{HM} identifies exponential height over a constant alphabet as a further direction. A subsequent seminar listing by Herrmann~\cite{Dresden} announces this growth rate. It gives no transition tables or proof. We make no priority claim for exponential height over a constant alphabet. Our results concern the simultaneous restrictions of commutativity and a single transposition, the exact height and leaf count of an explicit family, and the decision problem under the same restrictions.

Our construction puts the counter update in the binary operation. The unary permutation selects which of two tags receives data. Since every auxiliary state is available at every leaf, we must initialize the computation from the full state set and rule out shortcuts through unrelated term shapes. We show how to decode a successful source computation from any synchronizing term. For the exact costs we also track how much progress can coexist in different parts of one support.

The reachable-subset approach to synchronization appears in the tree-shift setting in Aubrun and B\'eal~\cite[Proposition~18 of the author manuscript]{AB}. Sichler~\cite[Theorem~1]{Sichler} represents algebras with two unary operations in commutative groupoids. Such a representation concerns homomorphisms. Here the required correspondence is between accepted source trees and singleton supports from unrestricted independent inputs. For the hardness proof we use the tree-intersection theorem of Veanes~\cite{Veanes}.

\subsection{Model and main results}
Let $A$ be a finite nonempty set, and let
\[
 f:A^2\longrightarrow A,
 \qquad w:A\longrightarrow A
\]
be total operations. A term is a finite rooted tree whose internal nodes are labeled by $f$ or $w$ with their respective arities. Each leaf occurrence is a distinct variable ranging independently over all of $A$. There are no nullary operation symbols. The \emph{support} of a term is its set of possible values, so
\begin{equation}\label{eq:support}
 \supp(x)=A,\qquad
 \supp(w(t))=w(\supp(t)),\qquad
 \supp(f(s,t))=f(\supp(s),\supp(t)),
\end{equation}
where $f(S,T)=\{f(a,b):a\in S,\ b\in T\}$. A term is \emph{synchronizing} if its support is a singleton.

Repeated displayed subterms always mean independent copies. Thus $f(t,t)$ takes a Cartesian square of supports. The two occurrences have disjoint inputs. For example, XOR on $\{0,1\}$ satisfies $x\mathbin{\mathrm{XOR}}x=0$ with a shared variable, but its value set on two independent full-carrier inputs is $\{0,1\}$.

Height counts edges, with a leaf of height zero. The \emph{expanded leaf count} counts every leaf occurrence, with no sharing of repeated subexpressions. Explicitly,
\begin{align*}
 \height(x)&=0,& \lf(x)&=1,\\
 \height(w(t))&=\height(t)+1,& \lf(w(t))&=\lf(t),\\
 \height(f(s,t))&=1+\max\{\height(s),\height(t)\},&
 \lf(f(s,t))&=\lf(s)+\lf(t).
\end{align*}
Write $H(A)$ for the least height and $M(A)$ for the least expanded leaf count of a synchronizing term. Both are $\infty$ if no such term exists.

\begin{theorem}\label{thm:main}
For each integer $n\geq3$, there is an explicitly defined algebra
$A_n=(A_n;f,w)$ with $18n+8$ states such that $f$ is total and commutative, $w$ is a single transposition, and, for $L=n(2^n-1)$,
\begin{equation}\label{eq:bounds}
 H(A_n)=4L+6,\qquad M(A_n)=2^{2L+6}.
\end{equation}
One term attains both minima.

For each $N\ge62$, put $n=\lfloor(N-8)/18\rfloor$. There is an $N$-state algebra $\widehat A_N$ with the same operation restrictions and the same two minima as $A_n$. In particular $H(\widehat A_N)=2^{\Theta(N)}$ and $M(\widehat A_N)=2^{2^{\Theta(N)}}$.
\end{theorem}

\begin{theorem}\label{thm:complexity}
Given explicit tables for a total commutative binary operation $f$ and a unary permutation $w$ that is a single transposition, deciding whether an independent-leaf synchronizing term exists is EXPTIME-complete under polynomial many-one reductions. The target signature has no nullary symbols. The conclusion still holds if $d(x)=f(x,x)$ is nonconstant and $d\circ d$ is constant.
\end{theorem}

The size parameter in Theorem~\ref{thm:main} is the number of states. A dense binary table has $\Theta(N^2\log N)$ bits under an ordinary explicit encoding. The growth statement is in $N$. Theorem~\ref{thm:complexity} uses this explicit-table input encoding. The exact minima refer to this family. We do not determine the largest possible minimum height among all $N$-state tables.

\subsection{Full contexts and tree automata}\label{sec:contexts}
The synchronization model agrees exactly with the full-context semantics used in~\cite[Sections~2--3]{HM}. Form a deterministic bottom-up tree automaton with state set $Q=A$, ranked alphabet
\[
 \Sigma=\{f^{(2)},w^{(1)}\},
\]
transitions $\delta_f=f$ and $\delta_w=w$, and final set $Q$. Given one of our term shapes, label its leaves $x_1,\ldots,x_\ell$ from left to right. This produces a full context, with each variable occurring once. Conversely, forgetting the variable names of a full context produces one of our term shapes. These operations preserve the entire tree and are inverse up to variable names.

The possible run states of a variable form all of $Q$. At an internal node, runs use the same unary image or binary Cartesian image as in~\eqref{eq:support}. Structural induction therefore gives equality of the run set and the support for every term. The correspondence preserves height and expanded leaf count exactly, and hence also their minima. Choosing every state final does not change the singleton-run requirement.

The variable names are not operation symbols. The alphabet is fixed as the state count grows, and it contains no nullary symbol. Although there are consequently no ground trees, synchronization of full contexts remains well-defined, as observed in~\cite[Remark~14]{HM}. No accessibility restriction from nullary symbols is imposed. Commutativity is a property of the binary transition table. The usual ordered tree syntax remains available.

\begin{corollary}\label{cor:question}
For every $N\geq62$, there is a synchronizing $N$-state deterministic bottom-up tree automaton over the fixed ranked alphabet $\{f^{(2)},w^{(1)}\}$ whose minimum synchronizing full-context height is $2^{\Theta(N)}$. Its binary transition is commutative and its unary transition is a single transposition.
\end{corollary}

Section~\ref{sec:compiler} gives one compiler, with a decoding theorem and a full-state initialization, used in both main results. Sections~\ref{sec:counter}--\ref{sec:padding} apply it to a rigid counter and prove the exact costs. Section~\ref{sec:complexity} applies it to tree-automata intersection and proves the complexity theorem. Section~\ref{sec:boundary} records a short boundary result for compatible unary control.

\section{A compiler from subset-valued source trees}\label{sec:compiler}
The source description used in this section permits undefined point transitions. Its subset semantics discards undefined outputs. The resulting target operation is nevertheless total. This distinction allows one common proof to cover a coordinatewise automata construction and a counter that also computes on cross-slot pairs.

\subsection{Source assumptions}
Let $I$ be a finite linearly ordered set with at least two elements. Partition a finite set $B$ into nonempty slots $B_i$ for $i\in I$. In each slot choose a poison $P_i$ and a distinct seed $c_i$. Put
\[
 P=\{P_i:i\in I\},\qquad C=\{c_i:i\in I\},
\]
and choose a good set $G\subseteq B\setminus P$. Write $\sigma(x)$ for the slot of $x$. A subset \emph{covers} if it meets every slot, and it is \emph{clean} if it contains no poison. A \emph{transversal} meets each slot in exactly one element. Thus $C$ is a clean transversal. The set $G$ need not be a transversal or even cover.

Let $\bot\notin B$ indicate an undefined transition, and let
\[
 \nu:B^2\longrightarrow B\cup\{\bot\}.
\]
No symmetry is assumed. For subsets, define the image by discarding undefined outputs:
\[
 \nu(S,T)=\{\nu(x,y):x\in S,\ y\in T,\ \nu(x,y)\ne\bot\}.
\]
Assume that for every pair of covering subsets $S,T\subseteq B$:
\begin{enumerate}
\item $\nu(S,T)$ covers;
\item $(S\cup T)\cap P\subseteq\nu(S,T)$.
\end{enumerate}
The second condition is \emph{poison persistence on covers}. Monotonicity of $\nu(S,T)$ in each argument follows directly from the image definition.

Source trees are full binary trees over one leaf symbol $e$ and one ordered binary symbol $g$, with values
\begin{equation}\label{eq:sourcevalues}
 V(e)=C,\qquad V(g(s,t))=\nu(V(s),V(t)).
\end{equation}
All source values cover. A source tree is \emph{accepted} when $V(t)\subseteq G$. If there is an accepted tree, let $h_*$ and $m_*$ be the separate minimum height and leaf count of accepted source trees. The source symbols $e,g$ supply neither a target constant nor a restriction on target leaves.

\subsection{The complete target table}\label{sec:table}
Take three disjoint tagged copies of $B$ and two new states $p,q$:
\[
 A=\{p,q\}\ \sqcup\ \D(B)\ \sqcup\ \Lc(B)\ \sqcup\ \Rc(B).
\]
We call $p,q$ \emph{anchors}. The unary operation $w$ exchanges them and fixes every tagged state. In particular, it is exactly one transposition. For $x\in B$, write $\D_x,\Lc_x,\Rc_x$ for its copies.

The total commutative binary operation is given by Table~\ref{tab:operation}, in which input pairs are unordered. In the $\Lc\Rc$ row, $x$ denotes the base of the $\Lc$ input and $y$ that of the $\Rc$ input.
\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Input pair & Output\\
\midrule
Two anchors & $p$\\
$p,\D_x$ & $\Lc_x$\\
$q,\D_x$ & $\Rc_x$\\
Either anchor with $\Lc_x$ or $\Rc_x$ & $p$\\
$(\D_x,\D_y)$, $(\D_x,\Lc_y)$, $(\D_x,\Rc_y)$ & $p$\\
$\Lc_x,\Lc_y$ & $\beta(x,y)$\\
$\Lc_x,\Rc_y$, with $\nu(x,y)\ne\bot$ & $\D_{\nu(x,y)}$\\
$\Lc_x,\Rc_y$, with $\nu(x,y)=\bot$ & $p$\\
$\Rc_x,\Rc_y$, with $\sigma(x)=\sigma(y)=i$ & $\D_{P_i}$\\
$\Rc_x,\Rc_y$, with $\sigma(x)\ne\sigma(y)$ & $p$\\
\bottomrule
\end{tabular}
\caption{The complete binary transition table. The $\Lc\Rc$ rows use the tag-defined argument order, irrespective of the physical order of the two target inputs.}
\label{tab:operation}
\end{table}

The reset gate $\beta$ is
\begin{equation}\label{eq:beta}
 \beta(x,y)=
 \begin{cases}
 p,&x,y\in G,\\
 \D_{c_{\sigma(a)}},&\text{exactly one input }a\text{ belongs to }G,\\
 \D_{c_{\min\{\sigma(x),\sigma(y)\}}},&x,y\notin G.
 \end{cases}
\end{equation}
The middle row chooses the slot of the good input. The last row uses the fixed slot order. The cases in Table~\ref{tab:operation} and~\eqref{eq:beta} cover every input pair. The gate $\beta$ is symmetric. In the $\Lc\Rc$ block, the $\Lc$ input is always the first source argument, even when it is the second target input. Thus $f$ is total and commutative although $\nu$ may be partial and noncommutative. The carrier size is
\[
 |A|=3|B|+2.
\]
The symbols for anchors, poisons, and tagged elements denote states, not nullary operations.

\subsection{The reset identity}
For $S,T\subseteq B$, let $b(S,T)$ be the untagged non-anchor output of the $\Lc\Lc$ block:
\[
 b(S,T)=\{a\in B:\beta(x,y)=\D_a\text{ for some }x\in S,y\in T\}.
\]

\begin{lemma}[Reset identity]\label{lem:reset}
For covering $S,T\subseteq B$,
\[
 b(S,T)=
 \begin{cases}
 \varnothing,&S,T\subseteq G,\\
 C,&\text{otherwise}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Every non-anchor gate output belongs to $\D(C)$. If both inputs lie in $G$, the output is always $p$. Otherwise choose an element outside $G$ in the largest slot $i$ containing any such element of $S\cup T$. By symmetry place the chosen element in $S$.

For each slot $j\leq i$, pair this element with any element of $T$ in slot $j$. If the partner belongs to $G$, the middle row of~\eqref{eq:beta} returns $\D_{c_j}$. If it does not, the minimum-slot row returns the same state. For $j>i$, every element of slot $j$ in $T$ belongs to $G$, by the choice of $i$, so the middle row again returns $\D_{c_j}$. Thus every representative of $C$ occurs. The proof permits multiple elements in a slot and makes no transversal assumption.
\end{proof}

\subsection{Support invariants}
For a support $S\subseteq A$, its untagged fibers are
\[
 S_\D=\{x:\D_x\in S\},\qquad
 S_\Lc=\{x:\Lc_x\in S\},\qquad
 S_\Rc=\{x:\Rc_x\in S\}.
\]
Let $r(X,Y)$ denote the untagged non-anchor output of the $\Rc\Rc$ block. Explicitly,
\[
 r(X,Y)=\{P_i:X\cap B_i\ne\varnothing,\ Y\cap B_i\ne\varnothing\}.
\]
Here $i$ ranges over $I$. For covers $X,Y$, this set is exactly $P$. An image with an empty operand is empty. Inspection of the table gives, for arbitrary supports $S,T$, the identities
\begin{align}
 (f(S,T))_\D={}&b(S_\Lc,T_\Lc)
 \cup\nu(S_\Lc,T_\Rc)
 \cup\nu(T_\Lc,S_\Rc)
 \cup r(S_\Rc,T_\Rc),\label{eq:fibersD}\\
 (f(S,T))_\Lc={}&
 [p\in T]S_\D\ \cup\ [p\in S]T_\D,\label{eq:fibersL}\\
 (f(S,T))_\Rc={}&
 [q\in T]S_\D\ \cup\ [q\in S]T_\D.\label{eq:fibersR}
\end{align}
In the last two lines, $[E]X$ denotes $X$ when condition $E$ holds and the empty set otherwise.

\begin{lemma}[Anchor and coverage invariant]\label{lem:invariant}
Every term support contains an anchor, and every nonempty tagged fiber meets every slot of $B$. A binary-free term has support $A$. Every term containing a binary node has exactly one anchor in its support.
\end{lemma}
\begin{proof}
At a leaf the assertions hold because its support is the whole carrier. Unary $w$ permutes anchors and leaves the fibers unchanged. At a binary node, pairing one anchor from each child produces $p$. No binary table entry produces $q$, so the result has exactly one anchor.

For coverage, the $\Lc$ and $\Rc$ fibers are unions of entire child $\D$ fibers copied by anchors. Every nonempty contribution to the $\D$ fiber is either $C$ from a reset, $P$ from the $\Rc\Rc$ block, or a $\nu$ image of two covers. These all cover, by Lemma~\ref{lem:reset} and the source assumptions. The fiber equations therefore prove coverage by induction. Finally, binary-free terms are unary chains applied to $A$, and $w$ is a permutation, so their support stays $A$. Above a binary root, a unary chain preserves the property of having exactly one anchor.
\end{proof}

The reset gate can replace a poisoned fiber by $C$. Poison persistence is used only inside $\nu$ images. This local property is enough for the decoding argument.

\subsection{Decoding arbitrary target terms}\label{sec:lower}
\begin{lemma}[Clean-fiber decoding]\label{lem:decode}
Let $T$ be any target term, and let $S$ be one of its nonempty clean untagged fibers. There is a source tree $t$ satisfying all three bounds simultaneously:
\begin{equation}\label{eq:decode}
 V(t)\subseteq S,\qquad
 \height(t)\leq\height(T),\qquad
 \lf(t)\leq\lf(T).
\end{equation}
\end{lemma}
\begin{proof}
We induct on the target term. A leaf has no clean fiber because each of its fibers is $B$ and contains every poison. A unary node preserves the fibers and leaf count and increases target height by one, so the induction hypothesis applies directly.

Consider a binary node $T=f(T_1,T_2)$. If $S$ is its clean $\D$ fiber, every nonempty contribution in~\eqref{eq:fibersD} is a subset of $S$ and hence clean. The $\Rc\Rc$ contribution must be empty, since any nonempty one contains $P$. If the reset contribution is nonempty, it is $C$, and the source leaf $e$ satisfies~\eqref{eq:decode}.

Otherwise some $\Lc\Rc$ contribution is nonempty. Its two participating child fibers cover by Lemma~\ref{lem:invariant}. Poison persistence forces both fibers clean. Decode them by induction to source trees $t_\Lc,t_\Rc$, named according to their participating tags rather than their order as target children. Monotonicity of source images gives
\[
 V(g(t_\Lc,t_\Rc))\subseteq S.
\]
Its height is at most one plus the maximum of the two target child heights, and its leaf count is at most the sum of the two target child leaf counts. This gives both desired inequalities.

If $S$ is instead a clean $\Lc$ or $\Rc$ fiber, it contains an entire nonempty child $\D$ fiber copied by an anchor, by~\eqref{eq:fibersL}--\eqref{eq:fibersR}. That child fiber is clean. Its inductively decoded source tree has value in $S$ and its costs remain within those of $T$.
\end{proof}

The lemma allows mixed tagged supports, unrelated child syntax, and earlier resets. It extracts one certificate from a fiber without requiring a unique parsing of the target term.

\begin{proposition}[The first singleton gate]\label{prop:transfer}
If the target algebra has a synchronizing term, then an accepted source tree exists. When the source minima are finite, every synchronizing target term has height at least $h_*+1$ and expanded leaf count at least $2m_*$.
\end{proposition}
\begin{proof}
Inside a synchronizing term choose a singleton-support subterm $T$ with no singleton-support proper subterm. Its root cannot be a leaf or a unary node, because a leaf has full support and $w$ is bijective. Thus $T=f(T_1,T_2)$.

Each child has an anchor and nonempty data. Indeed, by Lemma~\ref{lem:invariant}, an anchor-only reachable support is already a singleton, while a binary-free support is the full carrier. Neither child can have a nonempty $\D$ fiber, since pairing any of its $\D$ states with an anchor of the other child would produce a tagged state in addition to the parent anchor $p$.

Having excluded $\D$, each child has nonempty $\Lc$ or $\Rc$ data. If either child has a nonempty $\Rc$ fiber, it meets the other child's $\Lc$ or $\Rc$ data. The resulting $\Lc\Rc$ or $\Rc\Rc$ contribution is nonempty and covers, again contradicting a singleton parent. Therefore both children have only $\Lc$ data, and those fibers cover.

Lemma~\ref{lem:reset} forces both $\Lc$ fibers to be subsets of $G$. Otherwise the parent would contain $\D(C)$. These fibers are clean. Decoding each child by Lemma~\ref{lem:decode} gives two accepted source trees. By the definitions of $h_*$ and $m_*$, each child has height at least $h_*$ and at least $m_*$ leaves. Hence
\begin{equation}\label{eq:transfer}
 \height(T)\geq h_*+1,\qquad \lf(T)\geq2m_*.
\end{equation}
Enclosing a subterm in a larger term cannot reduce either cost, so the inequalities hold for the original synchronizing term.
\end{proof}

The argument handles arbitrary mixed supports and child shapes. In particular, its leaf bound adds two independent source-leaf lower bounds at an unavoidable binary gate.

\subsection{Initialization from the full carrier}\label{sec:forward}
We next give the positive direction, using only full-carrier leaves. For a term or a support, write
\[
 \Sq_p(T)=f(T,T),\qquad \Sq_q(T)=f(w(T),w(T)),
\]
with independent copies at every occurrence. An ordinary square adds one unit of height and doubles leaves. A $q$ square adds two units of height and also doubles leaves.

For concise support calculations, an expression such as
$p+\D(S)+\Lc(T)$ denotes the disjoint union
$\{p\}\cup\D(S)\cup\Lc(T)$.

Put
\[
 U=C\cup P\cup\nu(B,B).
\]
Starting from one leaf $X$ with support $A$, four consecutive ordinary squares have supports
\begin{align}
 S_1&=p+\D(U)+\Lc(B)+\Rc(B),\label{eq:init1}\\
 S_2&=p+\D(U)+\Lc(U),\label{eq:init2}\\
 S_3&=p+\D(C)+\Lc(U),\label{eq:init3}\\
 S_4&=p+\D(C)+\Lc(C).\label{eq:init4}
\end{align}
For~\eqref{eq:init1}, the $\Lc\Lc$, $\Lc\Rc$, and $\Rc\Rc$ blocks contribute $C$, $\nu(B,B)$, and $P$, respectively. The two anchors copy $B$ into both outer tags. At the next square only anchor $p$ is present, and the same three blocks again give $U$, while $\D(U)$ is copied into $\Lc(U)$. At the third square there is no $\Rc$ fiber. Since $U$ contains $P$, its $\Lc\Lc$ reset produces exactly $C$. The fourth square repeats that reset and copies only $C$ from the $\D$ fiber. This proves all four identities directly from the table.

A $q$ square applied to $S_3$ instead gives
\[
 p+\D(C)+\Rc(C).
\]
Thus the supports
\[
 E_\Lc(C)=p+\D(C)+\Lc(C),\qquad
 E_\Rc(C)=p+\D(C)+\Rc(C)
\]
are realized at heights $4$ and $5$, respectively, with $16$ leaves each.

\subsection{The positive direction and the compiler theorem}
Suppose first that $C\nsubseteq G$. For covers $S,T\subseteq B$, define
\[
 E_\Lc(S)=p+\D(C)+\Lc(S),\qquad
 E_\Rc(T)=p+\D(C)+\Rc(T).
\]
Direct evaluation gives
\begin{equation}\label{eq:mixedproduct}
 f(E_\Lc(S),E_\Rc(T))
 =p+\D(\nu(S,T))+\Lc(C).
\end{equation}
Undefined $\nu$ outputs contribute only $p$, already present from the anchors. Because $C\nsubseteq G$, an ordinary square or a $q$ square of~\eqref{eq:mixedproduct} yields, respectively, $E_\Lc(\nu(S,T))$ or $E_\Rc(\nu(S,T))$. The initialized terms therefore give both mixed representations of every source value by induction on its source tree.

If a source value $S\subseteq G$ is accepted, two ordinary squares of its left representation give
\begin{equation}\label{eq:unlock}
 p+\D(C)+\Lc(S)
 \ \longmapsto\ p+\Lc(C)
 \ \longmapsto\ p+\D(C).
\end{equation}
The first square uses goodness of $S$. The second uses $C\nsubseteq G$. This supplies a pure seed. For arbitrary covering values $U,V$, the pure identities are
\begin{align}
 \Sq_p(p+\D(U))&=p+\Lc(U),\qquad
 \Sq_q(p+\D(V))=p+\Rc(V),\label{eq:puretags}\\
 f(p+\Lc(U),p+\Rc(V))&=p+\D(\nu(U,V)).\label{eq:pureproduct}
\end{align}
Replace every leaf of an accepted source tree by an independent copy of the pure-seed term, and use~\eqref{eq:puretags}--\eqref{eq:pureproduct} at its internal nodes. This gives a pure accepted support $p+\D(S)$. Two final ordinary squares give $p+\Lc(S)$ and then $\{p\}$.

If instead $C\subseteq G$, the source leaf is already accepted. Two ordinary squares of the initialized support $E_\Lc(C)$ give $p+\Lc(C)$ and then $\{p\}$. Together with the four initializing squares, this is a height-six witness with $64$ leaves. In this case the second terminal square does not give a pure seed, so the separate branch is necessary.

\begin{theorem}[Three-tag compiler]\label{thm:compiler}
For every source description satisfying the assumptions of this section, the target algebra on $3|B|+2$ states has one total commutative binary operation and one unary single transposition. It synchronizes if and only if an accepted source tree exists. If $h_*,m_*$ are finite, its minimum costs satisfy
\[
 H(A)\geq h_*+1,\qquad M(A)\geq2m_*.
\]
The target tables can be constructed in polynomial time from an explicit source table and its slot, seed, poison, and good-set data.
\end{theorem}
\begin{proof}
Totality, commutativity, and the unary cycle type follow from the complete table. Proposition~\ref{prop:transfer} proves the reverse implication and both lower bounds. The two forward branches above prove the positive implication. The target has $3|B|+2$ states, and every table entry is obtained by a source lookup, a slot comparison, or a membership test. Materializing all target entries therefore takes polynomial time.
\end{proof}

\section{Exponential height and doubly exponential leaves}\label{sec:counter}
We now instantiate the compiler with a total symmetric source operation. Fix $n\geq3$. Cell indices are $0,\ldots,n-1$, read modulo $n$. Each cell has five ordinary states
\[
 (i,b,t),\qquad
 (b,t)\in\{(0,\none),(1,\none),(0,\carry),(0,\idle),(1,\idle)\}.
\]
There is also a neutral state $z$. A \emph{configuration} contains one ordinary state from every cell and the neutral state. It is \emph{legal} if exactly one cell has a token different from $\none$.

\subsection{The local update and its first arrival}
At cell $i$, the update reads that cell's bit $b$ and its predecessor's token $u$. Its new bit and token are given by
\begin{equation}\label{eq:update}
 \Phi_i(b,u)=
 \begin{cases}
 (b,\none),&u=\none,\\
 (b,\idle),&u=\idle\text{ and }i>0,\\
 (1-b,\carry),&u\ne\none,\ (u=\carry\text{ or }i=0),\ b=1,\\
 (1-b,\idle),&u\ne\none,\ (u=\carry\text{ or }i=0),\ b=0.
 \end{cases}
\end{equation}
These cases are disjoint and exhaustive. In the carry-output case the new bit is zero, so the omitted state $(1,\carry)$ is never required. Simultaneous application of this rule, keeping $z$ fixed, defines a map $F$ on all configurations, including illegal ones.

Let $C$ be the configuration with all bits zero and an idle token at cell $n-1$, and let $G$ have all bits one and an idle token at cell $n-1$. Both contain $z$.

\begin{lemma}[First arrival]\label{lem:arrival}
The first $k\geq0$ for which $F^k(C)=G$ is
\[
 L=n(2^n-1).
\]
\end{lemma}
\begin{proof}
A legal configuration stays legal, and its token advances by one cell at each update. Starting from $C$, the token is at $n-1$ exactly at multiples of $n$. During each block of $n$ updates, it visits cells $0,1,\ldots,n-1$ in that order. At cell zero any incoming nonempty token starts an increment. A carry flips successive old one-bits to zero until the first old zero becomes one. The token then becomes idle and preserves the remaining bits. Thus each block adds one modulo $2^n$ to the little-endian bit value.

For the first $2^n-1$ completed increments no overflow occurs, so the token is idle at the end of every block. Among completed blocks, the all-one bit string first occurs at the end of block $2^n-1$. At intermediate times the token has the wrong position for $G$. This proves the asserted first arrival. No return to the original idle configuration after overflow is needed.
\end{proof}

\subsection{Slots and poisons}
Adjoin a poison state $P_i$ to each cell and a second neutral-slot state $P_*$. Let $B_i$ be the six states of cell $i$, and put $B_* =\{z,P_*\}$. The base set is
\[
 B=\bigsqcup_{i=0}^{n-1}B_i\ \sqcup\ B_*,
 \qquad |B|=6n+2.
\]
Use these sets as the slots in Section~\ref{sec:compiler}, ordered by $0<\cdots<n-1<*$. Their poison set is $P=\{P_0,\ldots,P_{n-1},P_*\}$. Their seed transversal and good set are the configurations $C$ and $G$ above. Clean transversals are exactly the configurations, whether legal or illegal. In particular, $c_*=z$.

Define a total symmetric operation $\psi:B^2\to B$ by the following cases.
\begin{enumerate}
\item If both inputs are in cell $i$, return $P_i$ if either is poison or if the two ordinary inputs differ. Return $z$ on two equal ordinary inputs.
\item If the inputs are in distinct neighboring cells, orient their unordered pair uniquely as $\{i,i-1\}$. Return $P_i$ if either input is poison. Otherwise, if the input in cell $i$ has bit $b$ and that in cell $i-1$ has token $u$, return $(i,\Phi_i(b,u))$.
\item Inputs in distinct nonneighboring cells return $z$.
\item Two inputs in the neutral slot return $z$ on $(z,z)$ and $P_*$ otherwise. One neutral-slot input and one cell input return $z$.
\end{enumerate}
Here $(i,\Phi_i(b,u))$ denotes the ordinary state with the bit and token prescribed by~\eqref{eq:update}. The orientation in the second case is unique for every $n\geq3$, including $n=3$. It would be ambiguous for $n=2$, which is excluded. Extend $\psi$ to set images by
\[
 \psi(S,T)=\{\psi(x,y):x\in S,\ y\in T\}.
\]

\begin{lemma}[Coverage, poison persistence, and rigidity]\label{lem:rigidity}
For covering subsets $S,T\subseteq B$:
\begin{enumerate}
\item $\psi(S,T)$ covers.
\item Every poison belonging to $S\cup T$ also belongs to $\psi(S,T)$.
\item If $\psi(S,T)$ is clean, then $S=T=U$ for a clean transversal $U$.
\end{enumerate}
For every clean transversal $U$, one has
\begin{equation}\label{eq:rigidity}
 \psi(U,U)=F(U).
\end{equation}
\end{lemma}
\begin{proof}
To obtain an output in cell $i$, pair an element of $S$ in slot $i$ with an element of $T$ in slot $i-1$. The neighboring-cell rule returns an element of cell $i$, whether or not an input is poison. Pairing neutral-slot elements supplies a neutral-slot output. This proves coverage.

If, for example, $P_i\in S$, pairing it with any element of $T$ in slot $i$ returns $P_i$. The same reasoning applies to $P_*$ and to poisons in $T$. Thus a clean output forces both inputs clean. If the output is clean, every same-cell pair from $S\times T$ consists of equal ordinary states. Because both sets meet every cell, their fibers in each cell must be the same singleton. Their neutral fibers must both be $\{z\}$. This proves the third assertion.

Finally, for a clean transversal $U$, neighboring-cell pairs give exactly the simultaneous updates defining $F(U)$. Same-cell pairs, nonneighboring-cell pairs, and pairs involving the neutral slot add only $z$, which already belongs to $F(U)$. This proves~\eqref{eq:rigidity}, without assuming legality.
\end{proof}

\subsection{The counter source and its minimum costs}
Set $\nu=\psi$ everywhere, with no undefined pair. Lemma~\ref{lem:rigidity} verifies both source assumptions of Section~\ref{sec:compiler}. Use the values~\eqref{eq:sourcevalues}, so acceptance means $V(t)\subseteq G$.

\begin{lemma}[Source costs]\label{lem:source}
The minimum height of an accepted source tree is $L$, and its minimum leaf count is $2^L$.
\end{lemma}
\begin{proof}
Every source value covers, by Lemma~\ref{lem:rigidity}. An accepted value is therefore exactly the transversal $G$, so it is clean. Poison persistence forces every descendant value of an accepted tree to be clean. Rigidity then implies that each internal node has two equal child values $U$ and parent value $F(U)$.

Consider any root-to-leaf path of length $d$. At the leaf the value is $C$. On each upward edge the value changes by $F$. Consequently $F^d(C)=G$. Lemma~\ref{lem:arrival} gives $d\geq L$ for every such path. Thus the tree has height at least $L$. Moreover, none of its first $L$ levels ends in a leaf. Its $2^L$ nodes at depth $L$ have disjoint nonempty descendant subtrees, so it has at least $2^L$ leaves.

Conversely, set $t_0=e$ and $t_{k+1}=g(t_k,t_k)$ with independent copies. By~\eqref{eq:rigidity}, $V(t_k)=F^k(C)$, so $t_L$ is accepted and has height $L$ and $2^L$ leaves.
\end{proof}

This argument does not require the source tree to be balanced, the update $F$ to be injective, or all occurrences of the same value to have equal depth. First arrival is applied separately to every path.

Let $A_n$ be the resulting target algebra of Theorem~\ref{thm:compiler}. It has
\[
 |A_n|=3(6n+2)+2=18n+8.
\]
Its $\Lc\Rc$ block uses $\D_{\psi(x,y)}$ on every input pair, including pairs from different slots. The $\Rc\Rc$ block remains exactly the block in Table~\ref{tab:operation}, with same-slot poison outputs and cross-slot anchor outputs. These two blocks play different roles.

The compiler theorem gives $H(A_n)\ge L+1$ and $M(A_n)\ge2^{L+1}$. To determine the exact costs we next exploit the interaction of the three tags.

\subsection{A single witness for both costs}\label{sec:upper}
Since $C\nsubseteq G$, the construction in Section~\ref{sec:compiler} first obtains a pure seed and then evaluates a source tree again. For the counter we can instead advance two configurations together. Write
\[
 W_\tau(X,Y)=p+\D(X)+\tau(Y),\qquad \tau\in\{\Lc,\Rc\}.
\]
The first entry records the configuration in the middle fiber and the second the one in the side fiber. Section~\ref{sec:forward} gives terms $U_0,V_0$ with supports $W_\Lc(C,C),W_\Rc(C,C)$, heights $4,5$, and $16$ leaves each. Recursively put
\[
 U_{r+1}=f(U_r,V_r),\qquad V_{r+1}=f(w(U_r),w(V_r)).
\]
If the supports at step $r$ are $W_\Lc(X,Y),W_\Rc(X,Y)$, the next two supports are
\[
 W_\Lc(F(Y),X),\qquad W_\Rc(F(Y),X).
\]
Indeed, the two copies of $X$ are sent to the same side by the two anchors. By Lemma~\ref{lem:rigidity}, the only middle contribution is $\psi(Y,Y)=F(Y)$. Each step doubles the common leaf count. The two new heights exceed the larger old height by one and two, respectively, so the two heights at step $r$ are $4+2r$ and $5+2r$.

Two steps replace $(X,Y)$ by $(F(X),F(Y))$. Consequently $U_{2L}$ has support $W_\Lc(G,G)$. Two ordinary squares give
\[
 p+\D(G)+\Lc(G)\ \longmapsto\ p+\Lc(G)\ \longmapsto\ \{p\}.
\]
Thus $\Sq_p(\Sq_p(U_{2L}))$ has height $4L+6$ and $16\cdot 2^{2L}\cdot4=2^{2L+6}$ leaves.

\subsection{Lower bounds for arbitrary terms}\label{sec:exact}
The witness keeps two copies of the counter in step. A competing term could use different configurations, keep several tags at once, or discard a fiber before reaching a singleton. We track the progress of the middle and side fibers separately. For height we must also account for the unary gate needed to change an anchor.

Put $J=2L$. For a fiber $X\subseteq B$ define
\[
 c(X)=
 \begin{cases}
 -\infty,& X\cap P\ne\varnothing,\\
 J+1,& X=\varnothing,\\
 2\min\bigl(\{L\}\cup\{t\in\mathbb Z_{\ge0}:F^t(C)\subseteq X\}\bigr),
       &\text{otherwise}.
 \end{cases}
\]
If $X\subseteq X'$ then $c(X')\le c(X)$, since adding elements preserves each orbit inclusion and can introduce a poison. In particular $c(C)=0$, and $c(G)=J$ by first arrival. If $Y$ is a clean transversal, then
\begin{equation}\label{eq:scorestep}
 c(F(Y))\le c(Y)+2.
\end{equation}
Indeed, if $c(Y)<J$, inclusion of an orbit configuration in $Y$ is equality, so one more update suffices. If $c(Y)=J$, the cap gives the inequality. This covers configurations off the orbit as well.

For a term of support $S$ put
\[
 d=c(S_\D),\quad \ell=c(S_\Lc),\quad r=c(S_\Rc),\quad
 b=\min\{\ell,r\},\quad s=\min\{\ell,1+r\}.
\]
Put $u=0$ if $p\in S$ and $u=1$ otherwise. In the latter case $q$ is the only anchor. In this subsection $b,r$ without arguments denote scores. The score $b$ treats the two sides alike, while $s$ charges one more unit for a copy sent to the right. Use $-\infty$ as an absorbing element for addition, and define the increasing weight
\[
 W(-\infty)=0,\qquad W(j)=2^j\ (0\le j\le J),\qquad W(J+1)=2^{J+2}.
\]
The last value charges one further factor of four for an empty fiber after reaching the goal.

\begin{lemma}[Simultaneous cost bounds]\label{lem:charges}
For every term of height $h$ and expanded leaf count $k$,
\begin{align}
 h&\ge u+\max\{3+d,\ 4+s,\ 4+d+s\},\label{eq:hcost}\\
 k&\ge \max\{8W(d),\ 16W(b)\}.\label{eq:kcost}
\end{align}
\end{lemma}
\begin{proof}
Induct on the term. By Lemma~\ref{lem:invariant} every nonempty fiber covers. At a leaf all three fibers contain poisons. A unary step fixes the fibers, increases height by one and changes $u$ by at most one. Suppose the root is binary, so $u=0$. Give the two children indices $i,j$ and use subscripts for their quantities.

\smallskip\noindent\textit{The side bounds.}
Each child's middle fiber is copied into a side using an anchor of the other child. By monotonicity of the score,
\begin{equation}\label{eq:sidecost}
 b\le d_i,\qquad s\le d_i+u_j
\end{equation}
for either ordering of the children. These inequalities also hold when the copied fiber is empty, since $b,s\le J+1$. Adding $k_i\ge8W(d_i)$ and $k_j\ge8W(d_j)$ gives $k\ge16W(b)$. Choose the ordering with $u_i\ge u_j$. Then
\[
 h\ge1+h_i\ge4+d_i+u_i\ge4+s.
\]
In particular, if either child middle fiber contains a poison, some side of the parent contains that poison, even if the other child has both anchors. Then $s=-\infty$. For the remaining height estimates we may suppose $s$ finite whenever proving the joint bound $4+d+s$. In that case both $d_i,d_j$ are finite by~\eqref{eq:sidecost}.

\smallskip\noindent\textit{A poisoned middle fiber or a missing side.}
If $d=-\infty$ we are done. If child $i$ has neither side, all four middle contributions in~\eqref{eq:fibersD} vanish. Thus $d=b_i=s_i=J+1$. The child bounds give $k\ge16W(b_i)\ge8W(d)$ and $h\ge5+s_i\ge3+d$. Moreover
\[
 h\ge5+s_i+d_i+u_i\ge4+d+s
\]
since $s\le d_i+1$. Henceforth each child has at least one side.

\smallskip\noindent\textit{The seed cost.}
Suppose $d=0$. Any term of at most three leaves has a right fiber containing a poison. To see this, ignore unary gates above its top binary gate. A one-leaf term has full support. With two leaves, both children have full support and the right fiber contains $B$, while the middle fiber contains $P$ by the right-right block. With three leaves the one-leaf child supplies $q$ to copy this poisoned middle fiber into the right fiber. If either child of the present root had at most three leaves, its poisoned right fiber would meet a side cover of the other child. The right-right block or poison persistence in the mixed block would give a poisoned middle fiber, contrary to $d=0$. Thus both children have at least four leaves and hence height at least two. This gives $k\ge8=8W(0)$ and $h\ge3$. The joint bound is just $h\ge4+s$.

\smallskip\noindent\textit{Progress beyond the seed.}
Let $d>0$. Two nonempty right fibers would contribute $P$. Whenever both left fibers are present they must both be contained in $G$, since otherwise the reset contributes $C$ and $d\le0$. A covering subset of $G$ equals $G$.

If neither child has a right fiber, both have only the goal on the left. Then $d=J+1$ and $b_i=b_j=s_i=s_j=J$. Consequently
\[
 k\ge32W(J)=8W(J+1),\qquad h\ge5+J\ge3+d.
\]
Choose $i$ with $u_i\ge u_j$. By~\eqref{eq:sidecost},
\[
 h\ge5+u_i+d_i+J\ge4+d+s.
\]

Otherwise let $i$ have a right fiber and let $j$ have only a left side. Their mixed image is clean, so Lemma~\ref{lem:rigidity} forces these two fibers to equal the same clean transversal $Y$. The middle fiber is $F(Y)$, since any left-left contribution is empty. Thus $d\le J$ and $c(Y)\ge d-2$ by~\eqref{eq:scorestep}. If $i$ also has a left fiber, it is $G$. It follows that
\[
 b_i,b_j\ge d-2,\qquad s_i\ge d-1,\qquad s_j\ge d-2.
\]
Here $d$ is even and at least two. Hence
\[
 k\ge32W(d-2)=8W(d),\qquad h\ge5+s_i\ge3+d.
\]
For the joint bound, if $u_i\ge u_j$ use child $i$ to obtain
\[
 h\ge5+u_i+d_i+s_i\ge4+d+d_i+u_j\ge4+d+s.
\]
If $u_i<u_j$, then $u_i=0$ and $u_j=1$. The estimate from child $i$ alone would allow a loss of one unit, since $s\le d_i+1$. Use child $j$ instead. Its weaker estimate $s_j\ge d-2$ is offset by $u_j=1$, and the opposite copy inequality gives $s\le d_j+u_i=d_j$. Thus
\[
 h\ge5+1+d_j+s_j\ge4+d+d_j\ge4+d+s.
\]
This exhausts the side patterns.
\end{proof}

A singleton support contains an anchor and therefore has all three fibers empty. Substituting $d=b=s=J+1$ into Lemma~\ref{lem:charges} gives
\[
 h\ge4+2(J+1)=4L+6,\qquad
 k\ge16\cdot2^{J+2}=2^{2L+6}.
\]
The witness in Section~\ref{sec:upper} attains both bounds. For example, the $62$-state algebra has $L=21$, minimum height $90$ and minimum leaf count $2^{48}$.

\section{Exact padding and growth at every state count}\label{sec:padding}
The following padding observation applies to any algebra of the present signature whose unary operation is a permutation and has a fixed state.

\begin{lemma}[Fixed input clones]\label{lem:padding}
Let $A=(A;f,w)$ have at least two states, and suppose $w$ is a permutation fixing $a_*\in A$. Add any number of new states, all mapped to $a_*$ by a projection $\pi:A'\to A$ that fixes $A$. Define
\[
 f'(x,y)=f(\pi(x),\pi(y)),
 \qquad
 w'|_A=w,
 \qquad w'(x)=x\quad(x\in A'\setminus A).
\]
Exactly the same term shapes synchronize $A$ and $A'$, and both minimum costs are preserved.
\end{lemma}
\begin{proof}
The projection is surjective and satisfies $\pi w'=w\pi$ and $\pi f'=f(\pi,\pi)$. Induction on terms gives
\[
 \pi(\supp_{A'}(T))=\supp_A(T)
\]
for every $T$. If $T$ contains a binary node, every root value is an old state because binary outputs lie in $A$ and unary operations preserve $A$. Since $\pi$ fixes all old states, the equality of projected supports is then the literal equality
\[
 \supp_{A'}(T)=\supp_A(T).
\]
If $T$ is binary-free, its support is the full carrier in both structures because both unary operations are permutations. These supports are nonsingleton. Thus the synchronizing term shapes coincide. Heights and leaf counts depend only on the shapes, proving preservation of both minima.
\end{proof}

For any $N\geq62$, set
\[
 n=\left\lfloor\frac{N-8}{18}\right\rfloor,
 \qquad r=N-(18n+8).
\]
Then $n\geq3$ and $0\leq r\leq17$. Apply Lemma~\ref{lem:padding} to $A_n$, cloning any one tagged state. All tagged states are fixed by $w$. The resulting $\widehat A_N$ has exactly $N$ states, total commutative binary operation, and exactly the original single transposition.

Since $18n=N-8-r$, we have
\[
 \frac{N-25}{18}\leq n\leq\frac{N-8}{18}.
\]
The exact costs give
\[
 H(\widehat A_N)=4n2^n-4n+6,\qquad
 \log_2 M(\widehat A_N)=2n2^n-2n+6.
\]
Consequently
\begin{align*}
 H(\widehat A_N)&=\Theta(N2^{N/18})=2^{\Theta(N)},\\
 \log_2 M(\widehat A_N)&=\Theta(N2^{N/18}),
 \qquad M(\widehat A_N)=2^{2^{\Theta(N)}}.
\end{align*}

This completes the proof of Theorem~\ref{thm:main} and, by the exact correspondence in Section~\ref{sec:contexts}, Corollary~\ref{cor:question}.

\section{EXPTIME-completeness}\label{sec:complexity}
We reduce intersection nonemptiness for an input list of deterministic bottom-up tree automata to synchronization. The number of components is part of the input and is not fixed. Veanes~\cite[Theorem~2 and Corollary~3, printed p.~8]{Veanes} proves that intersection nonemptiness is EXPTIME-hard for a signature consisting of constants and one binary symbol. The normalization and target reduction below are explicit.

\subsection{Normalization to one constant}
Complete each original component by a rejecting sink if necessary. Suppose the common signature has constants $c_1,\ldots,c_m$, with $m\geq1$, and one ordered binary symbol $b$. For a completed component with state set $Q$, transition map $\delta$, and final set $F$, take disjoint new states
\[
 T_0,\ldots,T_m,\qquad V_q\ (q\in Q),\qquad
 U_{q,r}\ (q,r\in Q),\qquad \dagger.
\]
The new signature has one constant $e$, evaluated as $T_0$, and one ordered binary symbol $g$. Its only transitions not leading to the rejecting sink $\dagger$ are
\begin{align}
 g(T_0,T_j)&=T_{j+1} &&(0\leq j<m),\label{eq:normtags}\\
 g(T_j,T_0)&=V_{\delta(c_j)} &&(1\leq j\leq m),\label{eq:normconst}\\
 g(V_q,V_r)&=U_{q,r} &&(q,r\in Q),\label{eq:normpair}\\
 g(T_0,U_{q,r})&=V_{\delta(b)(q,r)} &&(q,r\in Q).\label{eq:normbinary}
\end{align}
Accept exactly the states $V_q$ with $q\in F$. The four ordered input patterns are disjoint. In particular, only~\eqref{eq:normtags} applies to $(T_0,T_0)$.

Set $t_0=e$ and $t_{j+1}=g(e,t_j)$. For original ground trees define
\begin{equation}\label{eq:encoding}
 E(c_j)=g(t_j,e),\qquad
 E(b(s,t))=g(e,g(E(s),E(t))).
\end{equation}
Induction gives $\operatorname{eval}(E(s))=V_{\operatorname{eval}_{\mathrm{old}}(s)}$ in each normalized component.

The reverse direction must also cover malformed syntax. The only term evaluating to $T_0$ is $e$, and the only term evaluating to $T_j$ is $t_j$, by~\eqref{eq:normtags} and induction on $j$. A term reaching $U_{q,r}$ must have the form $g(s,t)$ with children reaching $V_q,V_r$. A term reaching a $V$ state must therefore be either $g(t_j,e)$ for some $1\leq j\leq m$, or $g(e,g(s,t))$ with both $s,t$ reaching $V$ states. Induction on the term now gives a unique decoding through~\eqref{eq:encoding} to an original ground tree. The grammar of this decoding depends only on the common signature, not on the component's transition values. Any occurrence of the added sink $\dagger$ remains a sink at all ancestors, so it cannot occur beneath an accepted root.

It follows that a term accepted by every normalized component decodes to the same original tree in every component, and that tree is accepted by all original automata. Thus common acceptance is preserved in both directions. Each normalized component has
\[
 |Q|^2+|Q|+m+2
\]
states. Completing and materializing these explicit binary tables increases the input size only polynomially.

\subsection{The intersection instance of the compiler}
Let the normalized components be $(Q_j,g_j,r_j,F_j)$ for $1\leq j\leq k$, with $k\geq1$, where $r_j$ is the value of $e$. Make their state sets disjoint. Form the slots
\[
 B_j=Q_j\sqcup\{P_j\}\quad(1\leq j\leq k),
 \qquad B_*=\{z,P_*\},
\]
with any fixed linear order. There are at least two slots. Put
\[
 C=\{r_1,\ldots,r_k,z\},\qquad
 G=\left(\bigcup_{j=1}^kF_j\right)\cup\{z\}.
\]
Define the partial source map $\nu$ by
\begin{equation}\label{eq:intersectionnu}
 \nu(x,y)=
 \begin{cases}
 g_j(x,y),&x,y\in Q_j,\\
 P_j,&x,y\in B_j\text{ and at least one is }P_j,\\
 z,&x=y=z,\\
 P_*,&x,y\in B_*\text{ and at least one is }P_*,\\
 \bot,&\sigma(x)\ne\sigma(y).
 \end{cases}
\end{equation}
For covering sets, pairing elements in the same slot supplies an output in that slot. The same-slot poison rows preserve every input poison. Thus the two compiler assumptions hold, although $\nu$ need not be symmetric.

For a source tree $t$ over $e,g$, its value is exactly
\begin{equation}\label{eq:intersectionvector}
 V(t)=\{\operatorname{eval}_j(t):1\leq j\leq k\}\cup\{z\}.
\end{equation}
The leaf case is the definition of $C$. In the induction step, same-component pairs compute $g_j$, the neutral pair preserves $z$, and cross-slot pairs are discarded. Hence $V(t)\subseteq G$ is precisely common acceptance of $t$.

Theorem~\ref{thm:compiler} therefore produces a synchronizing target if and only if the original intersection instance is nonempty. Its number of states is
\[
 3|B|+2=3\left(\sum_{j=1}^k|Q_j|+k+2\right)+2,
\]
and its explicit tables are polynomial in the normalized input. The normalization was itself polynomial, so this is a polynomial many-one reduction. The target has exactly one total commutative binary operation and one unary single transposition, with no nullary symbols.

In this application a cross-slot $\Lc\Rc$ pair returns the anchor $p$, because its source value is undefined. In the counter application every such pair returns $\D_{\psi(x,y)}$. This difference is entirely in the source map $\nu$. The decoder, reset gate, initialization, and target totality proof are the same.

\subsection{Membership by support saturation}
Starting from the full set $A$, close the collection of nonempty subsets under $w$ and Cartesian $f$. A subset enters this closure if and only if it is the support of a target term, by induction on its construction and on term syntax. Consequently synchronization is equivalent to the appearance of a singleton.

There are at most $K=2^N-1$ nonempty subsets. One can repeatedly scan all known subsets and their ordered pairs, adding every new unary or binary image. There are at most $K$ passes that add a new subset, with at most $O(K^2)$ operations per pass, each computable in $\operatorname{poly}(N)$ time from the tables. This gives $2^{O(N)}\operatorname{poly}(N)$ time and places the problem in EXPTIME under the explicit-table encoding.

\subsection{What changes when an input is reused}
For every compiled table put $d(x)=f(x,x)$, now using the \emph{same} state twice. Both anchors and every middle state map to $p$. A left or right state maps to $p$ or a middle state. In particular $d(\Rc_{P_i})=\D_{P_i}$ whereas $d(p)=p$. Thus $d$ is nonconstant and $d(d(x))=p$ for every state $x$, including on negative instances of the reduction. The extra condition can be checked in linear time in the number of states given table access. This proves Theorem~\ref{thm:complexity} in both forms. The identity uses two binary gates with reused values. With fresh inputs at all four leaves the same shape has support $S_2$ in~\eqref{eq:init2}, which contains data.

\section{A boundary for compatible unary control}\label{sec:boundary}
The transposition in the construction is small, but its interaction with the binary table is essential. With identity unary control, the elementary descending-square sequence suffices. The same holds when the unary permutation is compatible with the binary operation.

\begin{proposition}\label{prop:boundary}
Let $A$ have $N$ states and a total binary operation $f$. If $w$ is the identity, or if $w$ is a permutation satisfying
\begin{equation}\label{eq:compatible}
 w(f(a,b))=f(w(a),w(b))\qquad(a,b\in A),
\end{equation}
then synchronization is decidable from the explicit tables in $O(N^3)$ time. Whenever synchronization is possible, $H(A)\leq N-1$.
\end{proposition}
\begin{proof}
First let $w$ be the identity. Put $S_0=A$ and $S_{i+1}=f(S_i,S_i)$. Monotonicity gives $S_{i+1}\subseteq S_i$ for all $i$. The sequence reaches a nonempty stable set $S$ with $f(S,S)=S$. This stable set is contained in every term support by induction. A leaf contains $S$, unary nodes do nothing, and the binary step follows from $f(S,S)=S$. Therefore a singleton support exists if and only if the descending sequence reaches a singleton. The sequence has at most $N-1$ strict decreases. Its $i$th set is realized by the perfect binary square term of height $i$. Each iteration requires at most $O(N^2)$ table lookups, so stabilization or synchronization is decided in $O(N^3)$ time.

Now suppose~\eqref{eq:compatible} holds and $w$ is a permutation. Every reachable support is $w$-invariant. This holds for $A$, and compatibility preserves invariance under $f$, while applying $w$ to an invariant set changes nothing. Erasing all unary nodes therefore preserves support and reduces the problem to the identity case. The same square terms and bounds apply.
\end{proof}

A permutation cannot move exactly one state, since moving one point to a fixed point would violate injectivity. The smallest possible nontrivial permutation support therefore already permits both the quantitative bounds of Theorem~\ref{thm:main} and the EXPTIME-completeness of Theorem~\ref{thm:complexity}, while identity unary control has a linear height bound.

\section{Concluding remarks}
The two exact minima describe expanded trees. For comparison, consider an acyclic description of a term in which each reference is unfolded with fresh leaves. Every synchronizing unfolding has a path of length at least $4L+6$, requiring at least that many distinct operation nodes. Conversely, the description in Section~\ref{sec:upper} uses at most six operation nodes to initialize both terms, at most four for each of the $2L$ steps, and two for the final squares. Thus the minimum number of operation nodes in this model is $\Theta(L)$. This counts sharing of syntax only. In detail, share the first three ordinary squares. The fourth ordinary square costs one gate, and a unary gate followed by a binary square gives the other initial term. Each later pair uses two binary gates and at most two unary gates. Sharing evaluated states changes the problem, as the two-gate identity illustrates.

It remains to determine the extremal exponential rate of minimum height under these operation restrictions. Even a more economical encoding of a counter could improve the coefficient $1/18$ in the exponent of the present construction.

\clearpage
\small
\subsection*{Research methods and AI assistance}
ChatGPT and Codex (OpenAI) contributed to the counter construction and proof development, including the simultaneous height and leaf bounds in Section~\ref{sec:exact}. They also assisted with proof review and wrote code for finite checks and Lean proofs. I used ChatGPT (GPT-6.3 Astra Pro) during this work. Exact model versions are unavailable for some earlier stages.

For example, one check constructed the tables for $3\le n\le7$, represented supports by bit sets and evaluated the witness in Section~\ref{sec:upper} using the Cartesian product rule~\eqref{eq:support}. Starting with the full support at height zero and leaf count one, it tracked height and leaf count by the recurrences in Section~1.1 and checked that the final support was a singleton with the costs in~\eqref{eq:bounds}. The proofs are independent of these finite checks. Separately, Lean~4.29.1 checked the exact height and leaf bounds for the concrete counter, including Lemma~\ref{lem:charges}. This includes the padded construction at all state counts $N\ge62$. The complexity classification still relies on the cited hardness theorem and the written resource analysis. AI review is distinct from these machine checks and from human peer review.

\paragraph{Code and data availability.} The Lean proofs and finite checks are available in the \href{https://github.com/qeva-org/synchronization-lean/tree/38592931aa69ea174b83e818efd451febe3df25a}{public software repository}~\cite{software}. No external datasets are required.
\paragraph{Funding.} This research received no specific grant from funding agencies in the public, commercial or nonprofit sectors.
\paragraph{Declaration of competing interest.} The author declares no competing interests.

\subsection*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
ChatGPT and Codex (OpenAI) generated most of the text and assisted with revision, comparison with prior work and proof review. Their mathematical contributions include the argument in Lemma~\ref{lem:charges}. I reviewed the preceding version in full and take responsibility for the work. I have personally checked and understood some, but not all, of the arguments.

\end{document}